\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Local physical returns and robust-gap mixing bounds for Pauli-positive quantum dynamics},pdfauthor={Mark Gladden},pdfsubject={Restricted quantum robustness-to-mixing converse}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\spec}{spec}

\newcommand{\Lcal}{\mathcal L}
\newcommand{\Vcal}{\mathcal V}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf 1}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\tmix}{t_{\mathrm{mix}}}
\title{Local physical returns and robust-gap mixing bounds\\for Pauli-positive quantum dynamics}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{16 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A dissipative spectral gap can coexist with a long nonnormal transient. We establish a local physical realization of a positive-system robustness-to-mixing argument. Consider qubits on a connected bounded-degree graph with uniformly bounded per-site generator strength and nonnegative off-diagonal entries in the standard traceless tensor-Pauli basis. If every sufficiently small one-site or graph-edge addition of completely positive trace-preserving channel generators preserves unique attraction and a size-independent actual decay gap, then the worst-state quarter trace-distance mixing time is $O(N\log(N+1))$. The stationary state may have arbitrary rank. A fixed autonomous measure-and-prepare menu connects every pair of nonidentity Pauli strings in at most $2N$ selected events, with explicit local diamond cost and full channel-induced loss. Once this physical access is supplied, the asymptotic bound follows from established weighted-Lyapunov theory of Hinrichsen and Plischke. We also retain a finite-delay spectral return bound on the original trace-zero operator space, aligned with the accepted Lean proof. The contribution is the physical menu, access, and resource accounting within this restricted class; generic signed or coherent dynamics remain outside the converse. We also construct an explicit correlated reset family on every cycle of at least four qubits and verify its entire local-channel perturbation ball, actual gap and global mixing bound by standard Dobrushin-style contraction.
\end{abstract}
\vspace{0.8em}]

\section{Introduction}
A nonzero eigenvalue gap controls late-time exponential rates, but it need not control the time required for an arbitrary initial state to approach stationarity. Nonnormality can delay the onset of the asymptotic regime. Finite-gap slow relaxation and its relation to localization of Liouvillian eigenmodes are already explicit in open-system models~\cite{haga}. The more demanding question is whether such a delay can survive \emph{every} sufficiently weak local physical perturbation while the actual gap remains uniformly positive.

The local-perturbation qualification matters. An arbitrary matrix perturbation need not be a quantum generator, and a physically allowed perturbation need not have the desired sign or support. A reset can accelerate all nonstationary modes. A return process must instead connect a surviving part of a transient to an earlier part of it, pay for the other transitions it introduces, and produce an eigenmode of the original dynamics rather than of a larger auxiliary representation.

Rakovszky, Gopalakrishnan, and von Keyserlingk discuss long transients, physical feedback, resolvents, and stability in their framework for dissipative phases~\cite{rakovszky}. Our result addresses a narrower mathematical question with different quantifiers: a uniform gap for all allowed local additions, every actual nonzero finite-volume eigenvalue counted, and worst-case \emph{global} state mixing. We also impose a substantial coordinate-positivity hypothesis. The theorem is not a proof of the general stable-phase conjecture.

The principal mathematical machinery is established positive-system theory. Hinrichsen and Plischke's Theorem~21(iii) gives a weighted $1$-norm transient estimate~\cite{hinrichsen}. Once the physical access construction below is available, that result directly yields our asymptotic bound: the perturbed Perron vector contracts the unperturbed dynamics, and short access paths bound the weight ratio. Their stability-radius results also explain the feedback sensitivity. We therefore claim no new generic positive-system stability principle. The specific contribution is a fixed-range CPTP menu with $O(N)$ access length, together with its compulsory loss, conventional diamond budget, and use of the actual physical spectrum.

The conclusion is $O(N\log(N+1))$ mixing, not the polylogarithmic mixing usually meant by rapid mixing in local many-body systems. It requires no reversibility, diagonalizability, bound on spectral projectors, or lower bound on stationary eigenvalues. Those omissions are paid for by the Pauli-positivity and robust-gap assumptions; they do not make a generic gap sufficient. The original conditional proof is constructive at the level of its return perturbations, not a verification of a many-body robustness ball. Section~\ref{sec:correlated-family} now supplies that premise for an explicit correlated-reset family by a separate forward-contraction argument.

\section{Setting and main result}\label{sec:setting}
Let $G=(V,E)$ be a finite connected simple graph with $N=|V|\ge1$ and maximum degree at most $g$. Each vertex carries a qubit. On the full $d=2^N$ dimensional Hilbert space, let $\Lcal$ be a time-independent local GKLS generator. Assume a decomposition into genuinely supported terms with nonempty supports,
\begin{equation}\label{eq:resource}
 \Lcal=\sum_X\Lcal_X,\qquad
 \max_{i\in V}\sum_{X\ni i}\norm{\Lcal_X}_\diamond\le J.
\end{equation}
The local interaction range and $J,g$ are uniform across a family. The diamond norm is the conventional stabilized induced trace norm, allowing arbitrary complex inputs and finite ancillas. The proof uses the consequence $\norm{\Lcal}_\diamond\le JN$.

For a unique globally attracting stationary density matrix $\pi$, define
\begin{align}
 d_{\Lcal}(t)&=\sup_{\rho\ \mathrm{state}}\tfrac12
       \norm{e^{t\Lcal}(\rho)-\pi}_1,\label{eq:distance}\\
 \tmix(1/4)&=\inf\{t\ge0:d_{\Lcal}(t)\le1/4\},\label{eq:mix}\\
 \Delta(\Lcal)&=\min_{\lambda\in\spec(\Lcal),\,\lambda\ne0}
                    (-\operatorname{Re}\lambda).\label{eq:gap}
\end{align}
Thus even an exponentially slow nonzero eigenmode contributes to $\Delta$. We do not remove a metastable band before taking the gap.

Let $P_0=I,P_1,\ldots,P_n$, $n=4^N-1$, be the standard Hermitian tensor-Pauli basis, normalized by $\tr(P_aP_b)=d\delta_{ab}$. Define the real trace-zero block
\begin{equation}\label{eq:metzler}
 K_{ab}=d^{-1}\tr[P_a\Lcal(P_b)],\qquad a,b\ne0.
\end{equation}
Our additional assumption is that $K$ is \emph{Metzler}: $K_{ab}\ge0$ for $a\ne b$. We call this specified-basis condition Pauli positivity. It is not Pauli diagonality, positivity of density matrices, or a consequence of complete positivity. The matrix exponential $e^{tK}$ is entrywise nonnegative, but its columns need not sum to at most one.

A sufficient local certificate is nonnegative off-diagonal entries in the \emph{full} local Pauli matrix of every supported term, including its identity column. Tensoring with exterior identity and summing preserves that condition on global nonidentity words. For example, reset to the $+1$ eigenstate of $Z$, with generator $\mathcal R_+-\id$, sends $I\mapsto Z$ and $X,Y,Z\mapsto-X,-Y,-Z$; nonnegative sums of such terms and the transfer generators of Section~\ref{sec:access} pass this cone test. This does not certify the robustness premise. Local traceless positivity alone is insufficient: reset to the $-1$ eigenstate has the same local block $-I$, but its affine action $I\mapsto-Z$ induces $I\otimes X\mapsto-Z\otimes X$ on two sites, a negative off-diagonal global entry.

The admissible additions are finite families
\begin{equation}\label{eq:ball}
 \Vcal=\sum_j r_j(\Phi_j-\id),\qquad r_j\ge0,
\end{equation}
where each $\Phi_j$ is a CPTP map on a single site or an edge of $G$, tensored with the identity on the exterior. For this supported decomposition set
\begin{equation}\label{eq:localnorm}
 \norm{\Vcal}_{\mathrm{loc}}
 =\max_i\sum_{j:i\in\operatorname{supp}\Phi_j}
               r_j\norm{\Phi_j-\id}_\diamond.
\end{equation}
Repeated labels are allowed. Every summand in \eqref{eq:ball} is a local GKLS generator: any Kraus family for $\Phi_j$ gives its jump operators. The premise below therefore follows from a robustness premise for all local GKLS perturbations on these supports, but uses only the additions in \eqref{eq:ball}.

\begin{theorem}[Local robust-gap converse]\label{thm:main}
Fix $J\ge0$, $g$, and $\varepsilon_0,\delta_0>0$, independently of $N$. Assume \eqref{eq:resource} and that the actual block \eqref{eq:metzler} is Metzler. Suppose every addition \eqref{eq:ball} with $\norm{\Vcal}_{\mathrm{loc}}\le\varepsilon_0$ leaves a unique globally attracting stationary state and satisfies
\begin{equation}\label{eq:robust}
             \Delta(\Lcal+\Vcal)\ge\delta_0.
\end{equation}
Then, for a constant $C=C(J,g,\varepsilon_0,\delta_0)$,
\begin{equation}\label{eq:conclusion}
                  \tmix(1/4)\le C N\log(N+1).
\end{equation}
The stationary state has no rank, product-state, or eigenvalue-conditioning restriction.
\end{theorem}
The zero addition is included, so the premise includes unique attraction of $\Lcal$ itself. Perturbations may depend on $N$ and may have rates tending to zero. They need not preserve the old stationary state, spatial symmetries, or the Metzler property. The specific return-menu perturbations constructed below preserve that property; the arbitrary perturbations admitted in Section~\ref{sec:correlated-family} need not. Checking finitely many perturbations cannot establish the premise.

Time units are fixed throughout the family. We choose a unit return interval in deriving \eqref{eq:conclusion}; a different fixed unit changes $C$. All logarithms are natural. Appendix~\ref{app:constants} gives an explicit sufficient coefficient matching the accepted formal estimate.

\section{Physical access to Pauli coordinates}\label{sec:access}
\subsection{A local transfer channel}
On one or two qubits let $D=2$ or $4$, and let $A,B$ be nonidentity local Pauli operators. Define
\begin{equation}\label{eq:channel}
 \Phi_{A\to B}(X)=\frac{\tr(X)I+\tr(AX)B}{D}.
\end{equation}
This is the measure-and-prepare channel with measurement effects $(I\pm A)/2$ and prepared states $(I\pm B)/D$. The effects are positive and sum to $I$, and the prepared operators are positive with trace one. Thus \eqref{eq:channel} is CPTP and unital. This is an instance of the established Holevo form, whose entanglement-breaking characterization is reviewed in Ref.~\cite{horodecki}; the channel class itself is not new.

Orthogonality of Pauli operators gives the exact action
\begin{equation}\label{eq:pauliaction}
 I\mapsto I,\qquad A\mapsto B,\qquad
 C\mapsto0\quad(C\ne I,A).
\end{equation}
When extended by exterior identity, its matrix $M$ on global nonidentity Pauli words is entrywise nonnegative. A live word either remains live or is killed; it is never sent to global identity. Its action on all other columns is retained, not replaced by an idealized isolated matrix entry.

\subsection{A fixed autonomous menu}
Choose a spanning tree of $G$. Include all $3^2=9$ source--target labels on each site and all $15^2=225$ on each tree edge. The same fixed menu is used for every initial state. For per-label rate $\varepsilon>0$, write
\begin{align}
 \Vcal_\varepsilon&=\varepsilon\sum_{j=1}^m(\Phi_j-\id),
      &m&=9N+225(N-1),\label{eq:menu}\\
 \eta&=m\varepsilon,
      &\nu&=9+225g.\notag
\end{align}
The conventional diamond bound $\norm{\Phi-\id}_\diamond\le2$ gives
\begin{equation}\label{eq:menubudget}
             \norm{\Vcal_\varepsilon}_{\mathrm{loc}}
                            \le2\nu\varepsilon.
\end{equation}
The corresponding actual trace-zero block is
\begin{equation}\label{eq:perturbed}
 K_\varepsilon=K+\varepsilon\sum_{j=1}^m M_j-\eta I.
\end{equation}
The scalar loss $-\eta I$ includes the contribution of every channel label. Dropping it would change the physical perturbation and the conclusion.

\begin{lemma}[Tree access]\label{lem:access}
Every nonidentity Pauli word can be sent to every other by a product of at most $2N$ labels from the fixed menu, with coefficient one and without visiting global identity or zero.
\end{lemma}
\begin{proof}
Root the tree. Process its edges from leaves to root. If the current parent--child pair is $II$, skip that edge. Otherwise send its current nonidentity pair to $ZI$ using \eqref{eq:channel}. This empties the child and leaves a live coordinate at the parent. Each edge is used at most once. A final one-site channel sends the root coordinate to $Z$, so at most $N$ labels compress the original word to $Z$ at the root and identity elsewhere.

Compress the target in the same way. Reverse that selected sequence and exchange the source and target of each label. The resulting labels are all in the menu and send the particular root word to the target. They do not invert the original channels on arbitrary inputs. Concatenation gives at most $2N$ events, each with coefficient one.
\end{proof}

\begin{figure}[t]
 \centering\includegraphics[width=\columnwidth]{tree_access.pdf}
 \caption{A selected Pauli-word witness on a rooted path, shown from left to right in each row. Compression sends the source to a single root marker; reversed target compression supplies expansion. The displayed support and transfer, for example $(2,3):ZY\to ZI$, identify each physical edge channel. All labels are present simultaneously in the autonomous menu. Arrows show terms selected in the proof, not scheduled control pulses. The illustrated word uses six events; the general upper bound is $2N$.}\label{fig:tree}
\end{figure}
Different source columns can use different selected words. This is legitimate because each is a nonnegative term in the expansion of the same matrix exponential. The dynamics does not observe a global Pauli word and choose its next event accordingly.

\section{A delay yields a slow eigenvalue}\label{sec:return}
\subsection{The physical spectrum is retained}
Trace preservation gives the full coefficient matrix
\begin{equation}\label{eq:affine}
                    \begin{pmatrix}0&0\\ b&K\end{pmatrix}.
\end{equation}
The affine column $b$ need not vanish. Writing an arbitrary operator as $c\pi+Y$, with $\tr Y=0$, replaces \eqref{eq:affine} by $0\oplus K$. The reconstruction map
\begin{equation}\label{eq:reconstruct}
               r\longmapsto d^{-1}\sum_{a=1}^{n}r_aP_a
\end{equation}
is an isomorphism onto the full complex trace-zero space.

Global attraction of physical states implies decay of every trace-zero operator: a Hermitian trace-zero operator is a scalar multiple of a difference of states, and complexification spans the rest. Hence $K$ has no zero or peripheral eigenvalue, and
\begin{equation}\label{eq:abscissa}
       \begin{aligned}
       \Delta(\Lcal)&=-\alpha(K),\\
       \alpha(K)&=\max_{\lambda\in\spec K}\operatorname{Re}\lambda.
       \end{aligned}
\end{equation}
The same identity holds for $K_\varepsilon$ whenever the perturbed generator is uniquely attracting. There is no kernel in \eqref{eq:reconstruct} that could erase a slow Perron eigenmode. The affine block decomposition and nondegenerate spectral correspondence are standard~\cite{puchala,jansen}; their role here is to identify the physical spectrum exactly.

\subsection{A physical delay supplies a column}
Set $S(t)=e^{tK}\ge0$. For a state $\rho$, the coefficients of $\rho-\pi$ obey
\begin{equation}\label{eq:coefficients}
       r_a=\tr[P_a(\rho-\pi)],\qquad |r_a|\le2,
       \qquad\norm{P_a/d}_1=1.
\end{equation}
The triangle inequality and entrywise positivity therefore imply
\begin{equation}\label{eq:slowcolumn}
 \begin{aligned}
 \tfrac12\norm{e^{T\Lcal}(\rho-\pi)}_1
  &\le\tfrac12\sum_a |(S(T)r)_a|\\
  &\le\one^{\mathrm T}S(T)\one.
 \end{aligned}
\end{equation}
If $d_{\Lcal}(T)\ge1/4$, some column $z$ satisfies
\begin{equation}\label{eq:column}
              \one^{\mathrm T}S(T)e_z\ge\frac1{4n}.
\end{equation}
This argument bounds the supremum directly; it does not need a state with all positive Pauli coordinates. Such a coefficient vector would generally not be a physical state.

\subsection{The return estimate with all losses}
By \eqref{eq:resource}, trace duality gives $|K_{aa}|\le JN$. Let $\Lambda=JN$. Then $K+\Lambda I\ge0$ entrywise. Nonnegative matrix comparison in \eqref{eq:perturbed} gives
\begin{equation}\label{eq:domination}
       S_\varepsilon(t):=e^{tK_\varepsilon}
                       \ge e^{-\eta t}S(t),\qquad t\ge0.
\end{equation}
For $\tau>0$ and $\varepsilon\tau\le1$, expand
\begin{equation}\label{eq:expansion}
 S_\varepsilon(\tau)=e^{-(\Lambda+\eta)\tau}
  \exp\!\left[\tau\left(K+\Lambda I+
                  \varepsilon\sum_jM_j\right)\right].
\end{equation}
For each source column choose a word ending at $z$ from Lemma~\ref{lem:access}. Its length $\ell$ is at most $k=2N$. Every discarded term is nonnegative, and
$(\varepsilon\tau)^\ell/\ell!\ge(\varepsilon\tau)^k/k!$. Thus
\begin{align}
 S_\varepsilon(\tau)&\ge c\,e_z\one^{\mathrm T},\label{eq:return}\\
 c&=e^{-(\Lambda+\eta)\tau}
                   \frac{(\varepsilon\tau)^k}{k!}.\notag
\end{align}
This is a coordinatewise series bound, not a survival probability. No stochastic column-sum assumption is imposed on $K$ or $K+\Lambda I$.

\begin{proposition}[Finite physical return bound]\label{prop:return}
Suppose $T\ge0$, $d_{\Lcal}(T)\ge1/4$, $\varepsilon,\tau>0$, $\varepsilon\tau\le1$, and $\Lcal+\Vcal_\varepsilon$ has a unique globally attracting stationary state. Then
\begin{equation}\label{eq:gapbound}
 \Delta(\Lcal+\Vcal_\varepsilon)
       \le\frac{\eta T+B_N(\varepsilon,\tau)}{T+\tau},
\end{equation}
where
\begin{align}
 B_N(\varepsilon,\tau)
  ={}&\log(4n)+(JN+\eta)\tau\notag\\
     &+2N\log\frac1{\varepsilon\tau}+\log((2N)!).\label{eq:budget}
\end{align}
\end{proposition}
\begin{proof}
Composition of \eqref{eq:return} with $S_\varepsilon(T)$ gives a nonnegative rank-one lower bound on $S_\varepsilon(T+\tau)$. Its spectral radius is
$c\one^{\mathrm T}S_\varepsilon(T)e_z\ge c e^{-\eta T}/(4n)$ by \eqref{eq:domination} and \eqref{eq:column}. Monotonicity of the spectral radius for nonnegative matrices and finite-dimensional spectral mapping yield
\[
 e^{(T+\tau)\alpha(K_\varepsilon)}\ge
                          c e^{-\eta T}/(4n).
\]
Take logarithms and use the actual-spectrum identity \eqref{eq:abscissa} for the perturbed generator. Substituting $c$ gives \eqref{eq:gapbound}.
\end{proof}
The logarithm of the return cost enters the bound. Treating $c$ as a direct Doeblin contraction coefficient would instead give a very poor mixing estimate. The spectral-return step is what makes the large coordinate dimension and small return coefficient affordable.

\subsection{Proof of Theorem~\ref{thm:main}}
Take $\tau=1$ and choose
\begin{equation}\label{eq:rate}
 \varepsilon=\min\left\{1,\frac{\varepsilon_0}{2\nu},
                                      \frac{\delta_0}{2m}\right\}.
\end{equation}
Then \eqref{eq:menubudget} places the perturbation in the stipulated ball and $\eta\le\delta_0/2$. The robustness hypothesis supplies both unique attraction and \eqref{eq:robust}; no separate outside-ball primitivity theorem is needed. Proposition~\ref{prop:return} gives, for every slow time $T$,
\begin{equation}\label{eq:delay}
  (\delta_0-\eta)T\le B_N(\varepsilon,1)-\delta_0,
  \qquad T\le\frac{2B_N(\varepsilon,1)}{\delta_0}.
\end{equation}
Here $m\le234N$ and $\varepsilon^{-1}=O(N)$ with constants depending only on the fixed parameters. Also $\log n=O(N)$ and $\log((2N)!)=O(N\log(N+1))$. Hence the final bound in \eqref{eq:delay} is at most $CN\log(N+1)$.

For completeness, set $B=CN\log(N+1)$. For each $s>0$, $d_{\Lcal}(B+s)<1/4$, since otherwise the slow-time bound gives $B+s\le B$. Thus the set in \eqref{eq:mix} is nonempty and contains qualifying times arbitrarily close above $B$. Its infimum is at most $B$, proving the stated mixing-time conclusion.

A delay-dependent rate also displays the mechanism. For $T\ge1$, set $\varepsilon=1/(mT)$. When this rate is in the robustness ball, or whenever unique attraction is otherwise established, \eqref{eq:gapbound} becomes
\begin{align}\label{eq:delayrate}
 \Delta(\Lcal+\Vcal_\varepsilon)\le
 \frac{1}{T+1}\big[&1+\log(4n)+JN+T^{-1}\notag\\
             &+2N\log(mT)+\log((2N)!)\big].
\end{align}
Its local size is at most $2\nu/(mT)=O((NT)^{-1})$. For a smaller prescribed finite-size ball one must reduce the rate and use \eqref{eq:gapbound}; admissibility is not automatic at a particular finite $N,T$.

\section{Exact controls and the positivity boundary}\label{sec:controls}
\subsection{Physical return versus depolarization}
For one qubit, take $\Lcal=\Phi_{X\to Z}-\id$. Its stationary state is $I/2$ and its trace-zero block is $K=-I+E_{ZX}$. It has a size-two Jordan block and actual gap one. The complete nine-label one-site menu gives
\begin{equation}\label{eq:jordan}
 K_\varepsilon=-I+E_{ZX}+\varepsilon(\mathbf J-9I),
\end{equation}
where $\mathbf J$ is the $3\times3$ all-ones matrix. With $\mu=\lambda+1+9\varepsilon$,
\begin{align}
 \det(\lambda I-K_\varepsilon)
        &=\mu(\mu^2-3\varepsilon\mu-\varepsilon),\label{eq:poly}\\
 \Delta_\varepsilon
        &=1+\frac{15}{2}\varepsilon
                 -\frac12\sqrt{9\varepsilon^2+4\varepsilon}.\label{eq:exactgap}
\end{align}
Consequently $\Delta_\varepsilon<1$ precisely for $0<\varepsilon<1/54$. The remaining eigenvalue and the negative square-root branch decay faster. By contrast, adding a depolarizing channel generator at rate $\varepsilon$ shifts the whole trace-zero block by $-\varepsilon I$ and gives gap $1+\varepsilon$.

\begin{figure}[t]
 \centering\includegraphics[width=\columnwidth]{exact_gap.pdf}
 \caption{Exact one-qubit gaps from \eqref{eq:exactgap}. The full return menu lowers the gap for $0<\varepsilon<1/54$; depolarization raises it. The legend records the unequal label counts: $\varepsilon$ is the rate of each of nine return labels or of the single depolarizing label. This is a mechanism control, not an equal-total-budget optimization. This fixed-dimensional example does not exhibit a closing gap, a size-growing memory, or a uniform robustness ball.}\label{fig:gap}
\end{figure}

The calculation verifies that a physical return can have the required direction of effect. It is not a new exceptional-point phenomenon. Figure~\ref{fig:gap} is generated from the closed formulas and checked against the actual $4\times4$ physical superoperator. The repeated unperturbed eigenvalue is handled symbolically in the exact check, rather than used as a floating-point certification.

\subsection{Why a positive envelope is insufficient}
Depolarization at rate $\gamma>0$ plus the Hamiltonian $H=\omega Z/2$ has the physical $X,Y$ block
\begin{equation}\label{eq:rotation}
           \begin{pmatrix}-\gamma&-\omega\\
                            \omega&-\gamma\end{pmatrix},
 \qquad \lambda_\pm=-\gamma\pm i\omega.
\end{equation}
For $\omega>\gamma$, replacing the negative off-diagonal entry by its absolute value produces a positive-envelope eigenvalue $-\gamma+\omega>0$, although the physical generator is mixing. In a doubled positive/negative-coordinate representation, this growing Perron mode lies in the kernel of the difference projection. It cannot be used to infer a physical slow mode. Squared coordinates and second moments likewise have different spectra.

A change of real coordinates does not always repair the problem. The rate-one directed four-cycle has spectrum $0,-2,-1+i,-1-i$. Its trace-zero spectral abscissa is $-1$, but $-1$ is not an eigenvalue. Every real Metzler matrix has its spectral abscissa as a real eigenvalue, so that trace-zero restriction cannot be similar to a real Metzler matrix. These controls make the restriction in \eqref{eq:metzler} substantive, rather than a choice of convenient notation.

\section{An explicit correlated family with a full robustness ball}\label{sec:correlated-family}
We supply a concrete family satisfying the preceding conditional premise, not a new generic stability principle. The argument uses standard oscillation/Dobrushin influence contraction, product formulas and finite-dimensional semigroup methods. It does not establish sharpness of the general converse or a memory regime. The direct strong-bulk-dissipation precedent is Ref.~\cite{montana}, Sec.~4.2, Proposition~4.4 and Corollary~4.5; Section~\ref{sec:comparison} compares that framework with this explicit specialization.

For each simple cycle on $N\ge4$ qubits let $E_i$ reset site $i$ to $I/2$, retaining the complementary marginal. Let $R_e$ reset an edge $e=\{i,j\}$ to $\tau_e=(I+Z_iZ_j/2)/4$, again retaining the complementary marginal. These are supported CPTP maps; $\tau_e$ is positive and has maximally mixed one-site marginals. Set
\begin{equation}\label{eq:correlated-base}
\Lcal_N=\sum_i(E_i-\id)+\frac1{64}\sum_e(R_e-\id).
\end{equation}
Consider any finite physical addition
\begin{equation}
\Vcal=\sum_\alpha r_\alpha(\Phi_\alpha-\id),\quad r_\alpha\ge0,
\end{equation}
where each CPTP $\Phi_\alpha$ is supported on one site or one cycle edge and extended by identity outside it. Repetitions and spatial inhomogeneity are allowed. For the specified supported decomposition assume
\begin{equation}\label{eq:correlated-ball}
\max_i\sum_{\alpha:i\in X_\alpha}r_\alpha
\|\Phi_\alpha-\id\|_\diamond\le\frac1{16}.
\end{equation}
This is the conventional stabilized diamond norm on complex inputs and arbitrary finite ancillas, not a bound on bare event rates. Near-identity channels may have very large rates. Perturbations need not preserve the old state, be reversible, be Schrödinger-unital or remain Pauli-positive.

\begin{theorem}[Correlated reset family]\label{thm:correlated-family}
For every $N\ge4$ and every addition \eqref{eq:correlated-ball}, $\Lcal_N+\Vcal$ has a unique globally attractive stationary density $\pi_\Vcal$. Every nonzero actual eigenvalue has real part at most $-1/2$, and
\begin{equation}\label{eq:correlated-mixing}
\sup_\rho\frac12\|e^{t(\Lcal_N+\Vcal)}\rho-\pi_\Vcal\|_1
\le2N e^{-t/2},\qquad t\ge0.
\end{equation}
Consequently its quarter-distance mixing time is at most $2\log(8N)$. The base generator has actual trace-zero tensor-Pauli Metzler block and resource bound $J=33/16$. Its stationary state has each one-site marginal $I/2$, but
\begin{equation}\label{eq:correlated-ZZ}
\tr(\pi_0 Z_iZ_{i+1})=1/262
\end{equation}
on every edge, and hence is not a product state.
\end{theorem}
\begin{proof}
\emph{Complex oscillations.} On observables let $P_i$ be normalized partial-trace conditional expectation, replacing site $i$ by identity, the adjoint of $E_i$. These commuting unital CP norm-one projections act on all complex operators. Define
\begin{equation}
\delta_i(A)=\|(I-P_i)A\|_\infty,\qquad
\delta_{\max}(A)=\max_i\delta_i(A).
\end{equation}
For $P_X=\prod_{i\in X}P_i$, telescoping commuting contractions gives
\begin{equation}\label{eq:correlated-telescope}
\|A-P_XA\|_\infty\le\sum_{j\in X}\delta_j(A).
\end{equation}
The common kernel consists exactly of scalars, since $P_{\rm all}A=2^{-N}\tr(A)I$. Thus $\delta_{\max}$ is a norm on the complex quotient by scalars. Also $\delta_{\max}(A)\le2\|A\|_\infty$ and $\|A-P_{\rm all}A\|_\infty\le N\delta_{\max}(A)$.

For a supported generator $B_X=r(\Phi_X-\id)$, let $T_X(t)=e^{tB_X^*}$ and $d_X=\|B_X\|_\diamond$. Its exponential is a channel by the Poisson expansion; its Heisenberg map is a contraction on all complex operators by unital CP Schwarz. It fixes $P_XA$, even when the Schrödinger map is nonunital. Norm duality and the integral formula give
\begin{equation}
\|B_X^*\|_{\infty\to\infty}\le d_X,\qquad
\|T_X(t)-I\|_{\infty\to\infty}\le t d_X.
\end{equation}
For $i\notin X$, commutation with $P_i$ gives $\delta_i(T_X(t)A)\le\delta_i(A)$. For $i\in X$, write $T_X(t)A=A+(T_X(t)-I)(A-P_XA)$ and use \eqref{eq:correlated-telescope} to obtain
\begin{equation}\label{eq:correlated-local}
\delta_i(T_X(t)A)\le\delta_i(A)+2td_X\sum_{j\in X}\delta_j(A).
\end{equation}
Outside the support we used full-channel contraction, avoiding an extensive error sum; inside, the cost is the diamond generator norm, not its event rate.

Onsite depolarization has semigroup $P_i+e^{-t}(I-P_i)$. It reduces its own oscillation by $e^{-t}$ and does not increase any other one. The oscillation vector after their simultaneous product is bounded componentwise by $e^{-t}$ times its original value.

\emph{Full local-budget comparison.} List all base edge terms and all perturbation terms as $B_X$, retaining repeated supports if needed. Define the nonnegative matrix $(A_X)_{ij}=2d_X$ if $i,j\in X$, zero otherwise. The preceding estimates give the comparison $\delta(T_X(h)A)\le(I+hA_X)\delta(A)$. The onsite product contributes $e^{-h}I$. For fixed $N$ and a fixed finite list, the Lie product formula with $h=t/m$ converges in operator norm to the full Heisenberg evolution. Its comparison product tends to $e^{tM}$, where
\begin{equation}
M=-I+\sum_X A_X.
\end{equation}
Indeed each step is $I+hM+O(h^2)$; the finite-list error vanishes as $m\to\infty$. Its constants need not be uniform in the number of channels. Continuity of the oscillations gives
\begin{equation}
\delta(e^{t(\Lcal_N+\Vcal)^*}A)\le e^{tM}\delta(A).
\end{equation}
Every support has size at most two, so the $i$th row sum of $\sum_XA_X$ is at most $4\sum_{X\ni i}d_X$. Each base edge costs at most $2/64$ in diamond norm; two incident edges cost at most $1/16$. The additions cost at most another $1/16$. Hence $M\one\le-\one/2$. Its offdiagonal entries are nonnegative, so positivity and differential comparison imply $e^{tM}\one\le e^{-t/2}\one$. We have proved the decisive complex quotient contraction
\begin{equation}\label{eq:correlated-contract}
\delta_{\max}(e^{t(\Lcal_N+\Vcal)^*}A)
\le e^{-t/2}\delta_{\max}(A).
\end{equation}
No finite sampling of the ball, spectral-projector assumption or stationary-state conditioning entered this estimate.

\emph{Density, spectrum and trace distance.} A finite-dimensional CPTP semigroup has a stationary density by Cesaro averaging: a time-$t$ shift changes an average over $[0,T]$ by trace norm at most $2t/T$, so a convergent subsequence has a stationary limit $\pi$. For any other stationary density $\sigma$, subtract $P_{\rm all}e^{t(\Lcal_N+\Vcal)^*}A$ in its pairing with $\sigma-\pi$. Equations~\eqref{eq:correlated-telescope} and~\eqref{eq:correlated-contract} give
\begin{equation}
|\tr((\sigma-\pi)A)|\le
\|\sigma-\pi\|_1N e^{-t/2}\delta_{\max}(A).
\end{equation}
Sending $t$ to infinity proves uniqueness. For arbitrary initial $\rho$ and $\|A\|_\infty\le1$, the same subtraction yields
\begin{equation}
|\tr((e^{t(\Lcal_N+\Vcal)}\rho-\pi)A)|
\le2N e^{-t/2}\delta_{\max}(A)\le4N e^{-t/2}.
\end{equation}
Complex trace/operator duality proves \eqref{eq:correlated-mixing} and global attraction; $t=2\log(8N)$ gives the stated quarter-distance bound.

A complex Heisenberg eigenoperator with nonzero eigenvalue $\lambda$ is nonscalar, so \eqref{eq:correlated-contract} applied to $e^{t\lambda}A$ gives $\Re\lambda\le-1/2$. The only zero eigenoperators are scalars. No nontrivial Jordan block at zero is possible, since a unital CP semigroup is operator-norm bounded whereas such a block grows polynomially. Zero is therefore algebraically simple. The Schrödinger adjoint has conjugate eigenvalues and the same real parts, so this is the actual physical decay gap, not a Hermitian-only or auxiliary-envelope test.

\emph{Base resource and Pauli cone.} Channel diamond distance is at most two. Thus the supported base local resource is
\begin{equation}
J\le2+2(2/64)=33/16.
\end{equation}
On a two-site Pauli basis $R_e$ sends identity to $I+ZZ/2$ and every traceless local Pauli to zero. Its offdiagonal coefficients, including its identity column, are nonnegative; subtracting the identity channel changes only the diagonal. The onsite resets likewise produce only diagonal decay. Tensor extension preserves these signs, including a local identity multiplied by a nonidentity exterior word. The actual full trace-zero tensor-Pauli block is therefore Metzler. Perturbed maps need not retain this property, and the contraction proof did not require it.

\emph{Actual stationary correlations.} Set $\Vcal=0$. For any one-site Pauli $P_i$, onsite depolarization contributes $-P_i$ and the two incident edges each contribute $-P_i/64$ because the reset marginal is maximally mixed. Thus $\Lcal_N^*(P_i)=-(1+2/64)P_i$, proving all one-site marginals of $\pi_0$ are $I/2$. For $O=Z_iZ_{i+1}$, onsite resets contribute $-2O$. Its own edge resets it to $I/2$, while the other two incident edges each reset exactly one endpoint with zero $Z$ mean. These three edges are distinct for every cycle $N\ge4$. Hence
\begin{equation}
\Lcal_N^*(O)=-(2+3/64)O+I/128.
\end{equation}
Stationarity proves \eqref{eq:correlated-ZZ}. A product of the one-site marginals would have zero such correlation, so the state is nonproduct. Entanglement is not asserted.
\end{proof}

The base family satisfies the inherited theorem with degree two, $J=33/16$ and full-ball parameters $(\epsilon_0,\delta_0)=(1/16,1/2)$. Thus its conditional $O(N\log(N+1))$ conclusion applies without an unverified family-specific robustness premise. The direct stronger $2\log(8N)$ bound applies to this strongly depolarizing reset family, not to the general converse. There is no claim of optimal constants, generic stable-phase equivalence, memory protection, a target Hamiltonian Gibbs family, or new formal verification. Classical influence/oscillation arguments supply an explicit application of high-noise forward stability, not a new general Dobrushin principle.

\section{Mixing and stability comparisons}\label{sec:comparison}
\subsection{Positive-system feedback and weighted norms}
Hinrichsen and Plischke's Theorem~21(iii) supplies the direct transient estimate used in an alternative route to Theorem~\ref{thm:main}~\cite{hinrichsen}. If $w>0$ and $w^{\mathrm T}K\le-cw^{\mathrm T}$, it gives
\begin{equation}\label{eq:weighted-standard}
 \norm{e^{tK}}_{1\to1}\le\kappa(w)e^{-ct},\qquad
 \kappa(w)=\frac{\max_iw_i}{\min_jw_j}.
\end{equation}
Take the rate in \eqref{eq:rate}. Tree access makes $K_\varepsilon$ irreducible, so it has a positive left Perron vector by their Remark~19. The robust actual gap gives $c=\delta_0-\eta>0$. Each menu edge bounds a ratio of Perron weights by $Q=(JN+\eta)/\varepsilon$; paths of length at most $2N$ give $\kappa(w)\le Q^{2N}$. Thus
\begin{equation}\label{eq:weighted-mixing}
 \tmix(1/4)\le
       \frac{\log(4n)+2N\log Q}{\delta_0-\eta}
       =O(N\log(N+1)).
\end{equation}
Appendix~\ref{app:weighted} gives the details. The continuous-time alternative is analytic. A separately checked finite Euler-iterate supplement covers its algebraic core, with the boundaries in Appendix~\ref{app:supplement}. The finite-delay bound in Proposition~\ref{prop:return} retains separate value and is not asserted to have the same constants.

Their structured-radius results are also close precedents. For Hurwitz Metzler $A$ and nonnegative $B,C$, Theorem~6 identifies the real and complex radii as $\norm{CA^{-1}B}^{-1}$ for monotone induced norms. Theorem~29 gives the prescribed-entry radius $1/\rho(-PA^{-1})$ for a nonnegative entry pattern $P$, and Theorem~32 gives a common transient estimate from a positive Lyapunov vector.

What must be supplied here is physical, not a new norm theorem. A local channel changes many global entries together, pays the loss in \eqref{eq:perturbed}, and must fit a per-site diamond budget. Lemma~\ref{lem:access} and \eqref{eq:menubudget} provide that implementation and its size dependence. Both proofs use only the selected menu perturbation at one positive rate for each $N$; the full-ball premise is a sufficient assumption stronger than the directions actually used. This observation is not a finite-sampling certificate for that premise.

\subsection{Stable phases and forward stability}
The uniformity condition in Ref.~\cite{rakovszky} concerns relaxation between nearby steady states, expressed using local observables. Its published discussion of the spectral conjecture treats exponentially near-unit channel eigenvalues as belonging to the steady-state manifold before defining the relevant gap. In contrast, \eqref{eq:gap} includes every nonzero finite-volume decay eigenvalue. A long transient in the present class therefore leads to a contradiction with the stipulated raw-gap premise. We neither identify the two gap conventions nor claim the same conclusion for general dissipative phases.

Cubitt, Lucia, Michalakis, and Perez-Garcia prove stability of local observables under rapid-mixing assumptions~\cite{cubitt}. That is a forward implication from mixing to stability, with a local observable conclusion. It does not supply the robust-actual-gap-to-global-mixing implication proved here.

For the forward high-noise application in Section~\ref{sec:correlated-family}, the closer comparison is Section~4.2 of Monta\~n\`a-L\'opez \emph{et al.}~\cite{montana}. Their Proposition~4.4 controls incoming influence relative to a bulk-dissipative cover and proves uniform stability of rapid mixing under sufficiently weak local Lindbladian additions; Corollary~4.5 treats commuting local terms with such a cover. Our onsite reset background is a commuting dissipative cover, while the correlated edge resets and allowed additions are controlled explicitly by the oscillation estimate. Theorem~\ref{thm:correlated-family} is an elementary self-contained reset-family specialization of this high-noise mechanism, with an actual Pauli-cone certificate and an exact nonproduct-state correlation. Its stated diamond radius $1/16$ and gap bound $1/2$ are derived here, not asserted as unchecked consequences of their constants. This forward application is distinct from the conditional converse in Theorem~\ref{thm:main}.

The quasifree comparison is also distinct. Proposition~4.11 of Monta\~n\`a-L\'opez \emph{et al.}~\cite{montana} treats translation-invariant quasifree dynamics on periodic lattices, one fermionic mode per cell, uniformly bounded interaction strength, and a uniform single-particle gap. It proves rapid mixing and its stability under sufficiently weak quasifree additions, including spatially nonuniform additions. In their conventions this single-particle gap equals the Liouvillian gap on the full operator space, and their mixing estimates control arbitrary initial states, not only Gaussian states. The separation is therefore structural, not a different gap convention: their proof controls two-dimensional momentum blocks and their perturbations retain quasifree structure. Theorem~\ref{thm:main} instead assumes Pauli positivity and physical gap robustness and concludes only polynomial mixing. Neither theorem is a converse of the other. Their Lemma~3.1 also gives a general forward perturbation estimate once a mixing time is known.

\subsection{Conditioning and coherent dynamics}
Zhou's spectral-projector estimates make explicit the factors that can accompany the Liouvillian gap~\cite{zhou}. We do not assume those projector bounds, but impose the two structural hypotheses of Theorem~\ref{thm:main} instead. Similarly, the gap estimates of Kastoryano and Eisert carry reversibility and stationary-conditioning assumptions~\cite{kastoryano}; the symmetrized gap of Mori and Shirai uses an invertible stationary state and a stationary-weighted adjoint~\cite{mori}. Their quantities and conclusions should not be identified with \eqref{eq:gap} and \eqref{eq:mix}.

Covariance alone gives invariant coherence modes, not positivity inside them~\cite{marvian}. Positive coherence-transport bounds can be envelopes rather than exact representations of a physical block~\cite{lostaglio}. A related analytic branch of this project assumes the much stronger literal form $K_q=A_q-i\omega qI$, with $A_q$ real Metzler in a specified ladder-operator basis and full $U(1)$ covariance. Its common rotation is removable. That branch requires a different charge-compatible channel construction and is deferred from this paper. It provides no claim about general coherent dynamics or internal phase interference. Hypocoercive methods address different structured coherent-transfer mechanisms~\cite{fang}.

\section{Formal scope and evidence}\label{sec:formal}
The retained predecessor Lean~4 and mathlib development~\cite{lean,mathlib} supports the conditional quantum theorem in Theorem~\ref{thm:main} through the physical-return route of Section~\ref{sec:return}. It includes local CPTP maps, tree access, state-to-column estimates, the full complex physical spectrum, resource bounds, and the actual mixing-time infimum. Its conventional diamond norm permits arbitrary complex inputs and finite ancillas: Hermitian dilation cancels the factor two between input and output, preserving the channel bound $2$ and the stated local radius. Physical supports of the additions are represented explicitly. Appendix~\ref{app:formal} identifies the 21-module endpoint and archived audit evidence.

Pauli positivity, source resources, and uniform attraction and actual-gap robustness remain premises of the general conditional theorem. Section~\ref{sec:correlated-family} verifies them for a specified correlated-reset family; no generic GKLS representation or stability theorem is supplied. A separate eight-module supplement, compiled with an audit module in the retained November 6 predecessor, proves finite local-word access, full-menu loss, weight-ratio and signed-vector Euler-iterate bounds. Its strictly positive left eigenvector is an explicit premise. It does not prove Perron-vector existence, passage to a continuous-time exponential, or new CPTP, physical-gap, diamond-resource or mixing-infimum joins. Appendix~\ref{app:supplement} states its exact scope. The archived 21-module physical proof was not recompiled in this pass. No new Lean compilation accompanies the present analytical family construction. The charged extension remains separate.

Deterministic scripts reproduce both figures and check the complete local channel menus, exact one-qubit polynomial, physical spectral residuals, and constants. The current companion claim map binds the integrated statements to package-local sources and distinguishes finite diagnostics from formal coverage. The retained PASS07 map is historical; neither its dated run flags nor earlier review receipts describe a new execution or review of this revision. No sampled check certifies an all-perturbation robustness ball.

\section{Discussion}
The physical construction makes an established positive-system mechanism available under local quantum perturbations. Three properties act together: the cone is a positive coordinate cone on the full trace-zero space, a physical fixed-range menu has short access paths inside that cone, and the accumulated loss can be made smaller than the hypothesized robust gap. The return coefficient may be very small because only its logarithm enters the eigenvalue estimate.

The unrestricted question remains open. General local quantum generators can have signs or phases that defeat positive comparison, and an auxiliary positive lift can lose the very mode needed for the conclusion. A useful extension must establish actual spectral visibility as well as physically admissible returns. Merely bounding absolute values or changing coordinates does not address both requirements.

The quantitative sharpness remains open. The $2N$ access bound, full local menu, and factorial estimate are sufficient and conservative. We do not infer that $N\log N$ is optimal, nor that every system in the class mixes that slowly. Beyond the correlated-reset family in Section~\ref{sec:correlated-family}, obtaining such balls for other target interacting families remains a distinct application question. Autonomous memory proposals~\cite{dunnweber} require comparison with their actual noise model and gap convention; this restricted theorem does not rule them out in general.

\section*{Research method and contributions}
Mark Gladden directed this research and manuscript preparation at EQP AI. OpenAI models contributed substantively to the derivations, code, literature comparison, criticism, formalization, and writing. Internal AI reviews and compiler audits are distinct from external human peer review. The underlying exploratory branches are retained separately; they are not additional theorems of this paper. The logarithmic-return strategy predates the present Pauli-coordinate construction within that research lineage.

\section*{Availability}
The accompanying research packet contains the editable manuscript, plotting and checking scripts, figure data, source and claim maps, the archived physical-proof evidence index, and the finite weighted supplement with compiler receipts. Historical research and comparison-source versions are preserved in the cumulative archive. No public deposition or external peer-review claim is made by this manuscript. A public, clean-machine formal release remains separate from the accepted archived build.

\appendix
\section{Explicit uniform constants}\label{app:constants}
In the time units used in \eqref{eq:rate}, define
\begin{align}
 A_*&=1+\frac{2(9+225g)}{\varepsilon_0}
                     +\frac{468}{\delta_0},\label{eq:Astar}\\
 H_*&=\frac{2\log4+J+\delta_0/2+2\log A_*+2\log2}
                          {\log2}+4.\label{eq:Hstar}
\end{align}
A sufficient constant in Theorem~\ref{thm:main} is
\begin{equation}\label{eq:Cstar}
                           C=2H_*/\delta_0.
\end{equation}
These expressions are intentionally not optimized. The elementary estimates below are the ones represented by the accepted formal growth coefficient.

For $N\ge1$, $m=234N-225\le234N$ and the rate \eqref{eq:rate} satisfies
\[
 \frac1\varepsilon
   =\max\left\{1,\frac{2\nu}{\varepsilon_0},
                      \frac{2m}{\delta_0}\right\}
   \le A_*N.
\]
Since $n=4^N-1$, the terms in \eqref{eq:budget} at $\tau=1$ obey
\begin{align*}
 \log(4n)&\le2N\log4,\\
 JN+\eta&\le(J+\delta_0/2)N,\\
 2N\log(1/\varepsilon)&\le2N\log A_*+2N\log(N+1),\\
 \log((2N)!)&\le2N\log2+2N\log(N+1).
\end{align*}
Use $\log(N+1)\ge\log2$ to obtain
\begin{equation}
                  B_N(\varepsilon,1)\le H_*N\log(N+1).
\end{equation}
Substitution into \eqref{eq:delay} proves \eqref{eq:Cstar}. Thus the exponential number of coordinates contributes only a linear term. The $N\log N$ cost comes from the bounded-length word, its small rate, and the factorial denominator.

\section{Weighted Lyapunov alternative}\label{app:weighted}
This is an analytic alternative added during manuscript revision, using Hinrichsen--Plischke Theorem~21(iii) and Remark~19~\cite{hinrichsen}. The continuous-time conclusion remains analytic and does not replace the archived physical endpoint. Appendix~\ref{app:supplement} separates a checked finite algebraic supplement from that conclusion. Set $P=\sum_jM_j$, $A=K_\varepsilon$, and $\Lambda=JN$, with the rate in \eqref{eq:rate}. By tree access, every distinct pair of coordinates is connected by a directed path of positive off-diagonal entries of $A$. Hence $A$ is irreducible Metzler. The robustness premise and \eqref{eq:abscissa} give $\alpha(A)\le-\delta_0$, so its positive left Perron vector satisfies
\begin{equation}\label{eq:left-perron}
                     w^{\mathrm T}A=\alpha(A)w^{\mathrm T}.
\end{equation}
If a selected menu event takes coordinate $j$ to a different coordinate $i$, then $P_{ij}\ge1$. All other off-diagonal contributions are nonnegative, and therefore
\begin{align}\label{eq:weight-edge}
 \varepsilon w_i
 &\le\sum_{r\ne j}A_{rj}w_r
   =(\alpha(A)-A_{jj})w_j\notag\\
 &\le(\Lambda+\eta)w_j.
\end{align}
The last line uses $K_{jj}\ge-\Lambda$, $P_{jj}\ge0$, and $\alpha(A)\le0$. With $Q=(\Lambda+\eta)/\varepsilon\ge m\ge9$, deleting self-transitions from an access word and multiplying \eqref{eq:weight-edge} along at most $2N$ edges gives
\begin{equation}\label{eq:weight-ratio}
                         \kappa(w)\le Q^{2N}.
\end{equation}
The Perron equation also gives the componentwise inequality
\begin{align}\label{eq:weight-decay}
 w^{\mathrm T}K
  &=(\alpha(A)+\eta)w^{\mathrm T}
                          -\varepsilon w^{\mathrm T}P\notag\\
  &\le-(\delta_0-\eta)w^{\mathrm T}.
\end{align}
Applying the cited weighted-norm theorem to $K$ proves \eqref{eq:weighted-standard} with $c=\delta_0-\eta\ge\delta_0/2$. For every state difference, \eqref{eq:coefficients} gives $\norm r_1\le2n$, whence
\begin{equation}\label{eq:weight-distance}
 d_{\Lcal}(t)\le\tfrac12\norm{e^{tK}}_{1\to1}(2n)
                   \le nQ^{2N}e^{-ct}.
\end{equation}
At the time displayed in \eqref{eq:weighted-mixing} the right-hand side is $1/4$, proving the mixing-infimum bound directly. Since $\varepsilon^{-1}\le A_*N$, $\eta\le\delta_0/2$, and $N\ge1$,
\[
 Q\le A_*(J+\delta_0/2)N^2.
\]
Together with $\log n=O(N)$ this yields the stated order. No positive physical Pauli-coordinate state, stochastic column-sum bound, or faithful stationary state was assumed. The physical menu supplies precisely the irreducibility, edge weight, path length, and loss controls needed to invoke the established estimate.

\section{Formal claim and source map}\label{app:formal}
The accepted endpoint is
\begin{center}\footnotesize
\nolinkurl{C133.Physical.physical_source_diamond_robust_mixing_time}
\end{center}
in \texttt{\small C133DiamondRobustness.lean}. It quantifies the source generator, an actual real Metzler trace-zero block, positive normalized stationary operator, nonempty support decomposition and conventional local diamond resource, a connected graph, and uniform local-channel attraction/gap robustness. It concludes an explicit positive coefficient times $N\log(N+1)$ for the actual quarter-mixing infimum. The finite-dimensional physical GKLS setting of Section~\ref{sec:setting} supplies its trace-annihilation and adjoint-preservation assumptions.

The 21 modules divide into the following interfaces. Names below omit the common prefix \texttt{\small C133} and suffix \texttt{\small .lean}.

\begingroup\raggedright
\paragraph{Literal physical channels.}
\texttt{\small MeasurePrepare}, \texttt{\small PauliChannels}, \texttt{\small TensorVisibility}, and \texttt{\small PhysicalAccess} construct the complex measure-and-prepare maps, prove complete positivity with arbitrary finite ancillas and trace preservation, and identify the actual tensor-Pauli action and support.

\paragraph{Constructive local access.}
\texttt{\small TreeAccess}, \texttt{\small AccessProducts}, and \texttt{\small TreeMenuResource} derive the paths from connectedness, identify their coefficient-one products, and count unoriented tree edges and site incidence. The needed paths are conclusions rather than additional hypotheses.

\paragraph{Full physical representation.}
\texttt{\small PauliRepresentation}, \texttt{\small PhysicalGenerator}, \texttt{\small PhysicalEvolution}, and \texttt{\small PhysicalSpectrum} give the complex trace-zero equivalence, generator and exponential conjugacy, extension of state attraction, and the nonzero physical spectrum with multiplicities. There is no auxiliary-spectrum substitution.

\paragraph{Trace-distance witness.}
\texttt{\small HermitianTraceNorm} and \texttt{\small SlowStateColumn} establish the physical trace norm, trace-dual and triangle bounds, actual state coefficients, and the nonnegative column witness. Positivity of an arbitrary Pauli-coordinate vector as a density matrix is not assumed.

\paragraph{Spectral return.}
\texttt{\small PositiveExponential}, \texttt{\small ComplexReturn}, \texttt{\small ExponentialSpectrum}, and \texttt{\small FiniteSpectralReturn} select positive series terms, retain the scalar loss, prove the complex spectral comparison and mapping joins, and derive the finite logarithmic return bound.

\paragraph{Resources and uniform growth.}
\texttt{\small ChannelResource} and \texttt{\small FiniteRobustness} derive the diagonal shift, admissible minimum rate, inverse-rate bound, and explicit uniform growth coefficient.

\paragraph{Conventional diamond and final source theorem.}
\texttt{\small ComplexTraceNorm} and \texttt{\small DiamondRobustness} close the arbitrary-complex trace-norm interface using Hermitian dilation, prove the literal local-ball and per-site-resource joins, select a tree inside the ambient graph, and obtain the lower-bounded nonempty mixing-time infimum.

The archived all-module run used Lean 4.35.0-rc4 and compiled all 21 case modules without reusing case dependencies. Its 171 printed audits contain only the standard axioms \texttt{\small propext}, \texttt{\small Classical.choice}, and \texttt{\small Quot.sound}. The accepted source, compiler, object, and audit pins are retained in the companion evidence. These are historical completed receipts, not a claim of a fresh compiler run for this manuscript.

The exact one-qubit spectral controls in Section~\ref{sec:controls} and the continuous-time conclusion of Appendix~\ref{app:weighted} remain analytic. The separate finite supplement below does not extend this physical endpoint. The separate Walsh-classical branch, unitary-dressing corollary, outside-ball primitivity proof, earlier pure-state and monotone branches, and charged extension are outside this endpoint. No claim about priority follows from the compiler result.

\par\endgroup
\subsection{Supplementary finite weighted reduction}\label{app:supplement}
A separate development in the namespace \texttt{\small C133P6} has eight scientific modules plus one audit module. It was compiled in the retained November 6 predecessor with Lean 4.35.0 using existing mathlib dependencies, without importing prior C133 case objects. Its 79 named-declaration audits use only the standard axioms listed above; three deliberately false control files are rejected. This does not constitute a clean-machine dependency installation or a replay of the older 4.35.0-rc4 physical chain.

The joined endpoint is
\begin{center}\footnotesize
\nolinkurl{C133P6.menu_euler_iterates_full_loss}.
\end{center}
Let $G_f$ be its finite connected local graph with a specified root, $N=|V|$, and $P_f$ the coefficient menu on every site and every edge of $G_f$. Write $m_f$ for the cardinality of that complete label type. The theorem assumes $K$ is Metzler, $K_{jj}\ge-\Lambda$, $\varepsilon>0$, $\delta\ge0$, and a \emph{strictly positive} vector $w$ satisfying
\begin{equation}\label{eq:finite-eigen}
 \begin{aligned}
 w^{\mathrm T}(K+\varepsilon P_f-m_f\varepsilon I)&=\alpha w^{\mathrm T},\\
 \alpha&\le-\delta.
 \end{aligned}
\end{equation}
Assume $Q_f=(\Lambda+m_f\varepsilon)/\varepsilon\ge1$ and set $c_f=\delta-m_f\varepsilon$.
For $h\ge0$, $h\Lambda\le1$, and $hc_f\le1$, it concludes for every real signed vector $x$ and every finite integer $k\ge0$ that
\begin{equation}\label{eq:finite-euler}
 \norm{(I+hK)^kx}_1
       \le Q_f^{2N}(1-hc_f)^k\norm{x}_1.
\end{equation}
Connected local-word access is constructed, not supplied as an extra hypothesis. The proof derives the selected-edge weight bound, the $Q_f^{2N}$ comparison, the weighted generator inequality, and a weighted bound for a nonnegative Euler step. Its algebraic statement allows $c_f\le0$; nontrivial decay requires $h>0$ and $c_f>0$. The sufficient half-gap condition is $\delta>0$ and $m_f\varepsilon\le\delta/2$. The rate in \eqref{eq:rate} supplies it for the chosen tree menu, not automatically for a larger input graph.

The modules, omitting the common prefix, are \texttt{\small Access}, \texttt{\small WeightedGenerator}, \texttt{\small MenuAlgebra}, \texttt{\small PathWeights}, \texttt{\small WeightedContraction}, \texttt{\small Euler}, \texttt{\small LocalPositivity}, and \texttt{\small Controls}. They also check per-support counts $9$ and $225$, exact full scalar loss, and the affine-column sign obstruction. The adapted access proof has an explicit finite reachability interface. In this supplement $m_f$ counts the input graph's full menu; the spanning-tree total $234N-225$, per-site incidence and physical norm joins are not newly derived. For the manuscript's chosen tree those joins remain in the archived physical development.

Perron-vector existence and the Euler limit to $e^{tK}$ are not formalized in this supplement. Nor are literal quantum channels, physical spectral visibility, complete trace norms, or Liouvillian mixing. Thus \eqref{eq:finite-euler} is finite coefficient algebra conditional on \eqref{eq:finite-eigen}, not a second formal proof of Theorem~\ref{thm:main} or of the continuous-time weighted estimate.

\section{Finite control reproduction}\label{app:controls}
The supplied script constructs each channel from \eqref{eq:channel} in the matrix-unit basis and independently reconstructs its Pauli matrix. For local dimensions $2$ and $4$, it checks the complete $9+225$ label sets for trace preservation, unitality, positive semidefinite Choi matrices, and the claimed Pauli action. These finite numerical checks accompany, rather than replace, the analytic channel proof.

For the one-qubit control, exact symbolic evaluation verifies \eqref{eq:poly}, the root at $\varepsilon=1/54$, and the sign comparison yielding \eqref{eq:exactgap}. The script also compares the analytic gap with the complete complex $4\times4$ physical superoperator on a deterministic grid of positive rates. The stationary eigenvalue is identified separately, not silently discarded by a broad near-zero threshold. Results and tolerances are written to the companion data file.

The tree figure is generated from an explicit four-site witness. Its source is $XIZY$, its root marker is $ZIII$, and its target is $IYIX$. The sequence is
\[
 \begin{aligned}
 XIZY&\to XIZI\to XZII\to ZIII,\\
 ZIII&\to IZII\to IYZI\to IYIX.
 \end{aligned}
\]
Each arrow changes the displayed neighboring pair by an available nonidentity-to-nonidentity transfer. The gap plot labels its nine-versus-one channel counts explicitly; its rates are not equal total budgets. A script verifies these actions and stores the selected supports and labels. The source and target are coordinate words, not physical state preparations. No random sampling, fitted curve, or external data is used in either figure.

\end{document}